\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=26mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor,booktabs}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Cross-ratio height and four rational projections},
pdfauthor={Mack Grenfell},
pdfsubject={The leading term of rational sum-difference exponents with four inputs},
linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -1ex minus -.2ex}
{1.35ex plus .2ex}{\normalfont\large\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{paper}{7pt}{7pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\SD}{\operatorname{SD}}
\newcommand{\eps}{\varepsilon}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\gap}{\delta}
\newcommand{\cR}{\mathcal R}
\newcommand{\cost}{\Phi}

\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Cross-ratio height and\\four rational projections\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 28 December 2026}\par}
\endgroup\vspace{11pt}
\noindent
\begingroup\small\textbf{Abstract.}
Suppose that $x$, $y$, $x+y$ and $x+ry$ each take at most $N$ values on a
finite set of rational pairs, where $1-r=p/q>1$ in lowest terms. For coprime
$a,b$ put $H=\max\{|a|,|b|\}$. We show that the least exponent $\sigma$ for
which $bx+ay$ always takes at most $N^\sigma$ values is
\[
                 \sigma=2-(1+o(1))\frac{\log p}{2\log H}
          \qquad\text{if }\ (\log p)^2=o(\log H),
\]
uniformly in the fourth input and in the target. For a fixed fourth input this
is $(2-\sigma)\log H\to\tfrac12\log p$. The formula can fail when
$\log H\asymp(\log p)^2$. We also find the leading term for families of
arbitrarily many input rows in a disk. The proofs are by entropy: a transfer
of independent noise from one pair of projections to the other, and a
Gaussian test in four rational coordinate systems. A separate section states,
without a complete proof here, a theorem checked in Lean: for every fixed
finite list of rational inputs, $(2-\sigma)\log H$ tends to the value of an
explicit optimisation.\par\endgroup

\section{Statements}

For $t\in\Q$ write $\pi_t(x,y)=x+ty$, and put $\pi_\infty(x,y)=y$.
For a finite $\cR\subset\Q\cup\{\infty\}$ containing $0,1,\infty$ and
$s\in\Q$, let $\SD(\cR;s)$ be the least real $\sigma$ such that
\begin{equation}\label{card}
 |\pi_s(E)|\le \Bigl(\max_{t\in\cR}|\pi_t(E)|\Bigr)^{\sigma}
                   \qquad(\varnothing\ne E\subset\Q^2\text{ finite}).
\end{equation}
The \emph{deficit} is $\gap(\cR;s)=2-\SD(\cR;s)$. A point is determined by
$x$ and $y$, so $\SD\le2$, and the two points $(0,0),(1,0)$ show that
$\SD\ge1$. Thus $0\le\gap\le1$. Logarithms are natural. Our standard
coordinates for four inputs are
\begin{equation}\label{data}
 \cR_r=\{0,1,\infty,r\},\qquad 1-r=p/q,\qquad
 s=a/b,\qquad H=\max\{|a|,|b|\},
\end{equation}
where $p>q>0$ and $a,b$ are integers with $b\ne0$, and both fractions are in
lowest terms. Write $\gap_r(s)=\gap(\cR_r;s)$.

\begin{thm}\label{main}
For each $\eps>0$ there is a $K_\eps>0$ such that for every choice
in \eqref{data},
\[
  K_\eps(\log p)^2\le\log H
   \quad\Longrightarrow\quad
   \left|\gap_r(s)\,\frac{2\log H}{\log p}-1\right|<\eps.
\]
In particular, for every fixed $r<0$,
$\gap_r(s)\log H\to\tfrac12\log p$ as $H\to\infty$.
\end{thm}

There is no restriction on the size of $E$ or on the real direction of
the target. For instance, with inputs $x$, $y$, $x+y$, $x-y$ the constant is
$\tfrac12\log 2$. Here $x-y$ is an \emph{input}. The exponent with the three
inputs $x,y,x+y$ and \emph{output} $x-y$ is a different problem, which this
paper does not address.

\paragraph{The projective invariant.}
An invertible rational linear change of variables, applied to all rows, does
not change \eqref{card}, and neither does multiplying a row by a nonzero
scalar. Given four distinct rational directions, send three of them to
$0,1,\infty$. If the fourth becomes $m/n$ in lowest terms, put
\[
                 p=\max\{|m|,|n|,|m-n|\}.
\]
Reordering the four directions replaces $m/n$ by another element of its orbit
under the group generated by $t\mapsto1-t$ and $t\mapsto1/t$. Both maps
preserve $p$, and one element of the orbit is negative. So $p$ depends only on
the set of four directions, and it agrees with the $p$ of \eqref{data}. A
fixed rational change of variables alters the height of a primitive row by
bounded factors (clear denominators in the matrix and its inverse). Hence for
\emph{any} four fixed rational input directions,
$(2-\SD)\log H\to\tfrac12\log p$, with $H$ the height of the primitive target
row in any fixed coordinates. For inputs which move with the target, $H$ in
Theorem~\ref{main} is measured in the coordinates \eqref{data}.

\begin{prop}\label{critical}
There are configurations \eqref{data} with $H$ arbitrarily large such that
\[
   32\log H\le(\log p)^2\le288\log H,\qquad
         \gap_r(s)\,\frac{2\log H}{\log p}\le\tfrac18 .
\]
There are also sequences with $\log p=o(\log H)$ along which
$\gap_r(s)\,2\log H/\log p\to0$.
\end{prop}

\begin{proof}
Take integers $M\ge2$ and $\ell\ge0$, and put
$r=-M^2$, $p=M^2+1$, $q=1$ and $s=H=M^{2\ell+1}$. Let $x,y$ run over
all integers with at most $d$ digits in base $M^2$, each digit in
$\{0,\ldots,M-1\}$. In base $M$ the nonzero positions of $x$ are even and
those of $sy$ are odd, so all $M^{2d}$ values of $x+sy$ are distinct.
The inputs $x,y$ take $M^d$ values, $x+y$ takes at most $(2M-1)^d$, and
$x-M^2y$ takes at most $(2M-1)^{d+1}$, since it has $d+1$ digits in
$\{-(M-1),\ldots,M-1\}$. So $M^{2d}\le(2M-1)^{(d+1)\SD}$. Letting
$d\to\infty$ gives
\begin{equation}\label{odd}
  \gap_r(s)\log(2M)\le 2\log 2,\qquad
  \gap_r(s)\,\frac{2\log H}{\log p}
        \le\frac{2(2\ell+1)\log 2}{\log(2M)},
\end{equation}
where the second bound uses $\log p\ge2\log M$. For the first assertion take
$M=2^{32(\ell+1)}$. The right side of the second bound is then at most
$1/8$, and the inequalities between $\log p$ and $\log H$ follow from
$2\log M\le\log p\le3\log M$ and $1/2<\log 2<1$. For the second take
$\ell\to\infty$ with $\ell=o(\log M)$.
\end{proof}

So in Theorem~\ref{main} the condition $(\log p)^2=o(\log H)$ cannot be
weakened to $\log p=o(\log H)$, nor to $(\log p)^2=O(\log H)$. We do not
determine what happens at the transition.

\begin{thm}\label{disk}
Let $A>B>0$ be coprime integers with $N=A^2+B^2$ odd. Suppose that
every direction in $\cR$ has a primitive integer row of squared Euclidean
norm at most $N$, and that
\[
        \{0,1,\infty,B/A,-A/B,-B/A,A/B\}\subseteq\cR .
\]
For every $\eps>0$ there is a $K_\eps>0$, independent of $A,B,\cR$ and of
the reduced fraction $s=a/b$, $b\ne0$, such that
\[
   \log H\ge K_\eps(\log N)^2\quad\Longrightarrow\quad
   \left|\gap(\cR;s)\,\frac{\log H}{\log N}-1\right|<\eps .
\]
\end{thm}

Here the row of the direction $t=m/n$ is $(n,m)$, the form $nx+my$, and the
row of $\infty$ is $(0,1)$. For example take $B=1$ and $A$ even. Then $\cR$
may consist of all directions whose primitive rows lie in the disk of radius
$\sqrt{A^2+1}$. The number of inputs is then unbounded.

\paragraph{Context and method.}
For three inputs Tao \cite[Theorem~1.3]{Tao} showed that the deficit has the
order of the reciprocal of a rational complexity of the target, which is
$\log H$. For more inputs Li \cite[Theorem~1]{Li} proved the corresponding
two-sided estimate, with constants depending on the number of inputs. For a
fixed fourth input this gives order $1/\log H$ (evaluating polynomials of
degree at most $d$ and coefficients at most $2^d$ at a fixed rational number
gives, after clearing denominators, integers of size $\exp(O_r(d))$, and
constant polynomials give the reverse comparison). For the dependence on the
number of inputs see \cite[Theorem~8]{Li} and Astra \cite{Astra}. The
constant in front of $1/\log H$ is a different matter. Tao
\cite[Theorem~1.4]{Tao} asked about it for three inputs, and Shin
\cite{Shin} corrected the constant there and gave an explicit construction.
We know of no earlier determination of it for four inputs.

The lower bound on the deficit uses a variational choice of law in the spirit
of \cite{GGMT}. The fourth input gives an estimate with no analogue for three:
passing independent noise from one pair of input rows to the other multiplies
its coefficient by $p/q$ at the cost of two mutual informations
(Lemma~\ref{noise}). A signed digit expansion then uses the full numerator
$p$, even when $p/q$ is close to one. Absorbing repeated digits by means of
independent sums is close to a device of Astra \cite[\S5]{Astra}. To let $p$
move we control all the sums needed at a cost logarithmic in their length.
For the upper bound on the deficit we adapt Shin's Gaussian construction
\cite{Shin}, averaging over four symmetries of the input rows.

Sections~\ref{local}--\ref{circle} prove the two theorems above.
Section~\ref{general} states the theorem for arbitrary fixed inputs, whose
proof is in the Lean files and only outlined here.

\section{Localizing a counterexample}\label{local}

We first prove the direction that bounds the number of outputs. It is
useful to allow a height cap and unreduced target coefficients.

\begin{prop}\label{scale}
There is an absolute $c>0$ with the following property.
Keep the input assumptions of \eqref{data}, let $0<\alpha<1$, and suppose
\begin{equation}\label{scalehyp}
        L\ge c(1-\alpha)^{-6}\log p,\qquad
        2\log\max\{|a|,|b|\}\le L\log p
\end{equation}
for integers $a,b$ with $b\ne0$. Then $\gap_r(a/b)L\ge\alpha$.
\end{prop}

For a set violating the desired inequality we mark one point per output.
The four input images then have nearly the square root of the number of
marks. We need them to lie in a common set of small doubling, with little
loss in this comparison. The argument starts with the three-edge walks of
\cite{SSV}, as used in \cite[Proposition~7]{Li}, and then enlarges the set in
a bounded number of steps.

\begin{lem}\label{localize}
Let $0<\xi<1$, let $N\ge1$ be an integer, and take $d$ sufficiently large in
terms of $\xi$. Suppose $F$ distinct marked points $(x,y)\in\Q^2$ have each of their four input images of size
at most $N$ and $F\ge N^2e^{-d}$. There is a set $S\subset\Q$ of size
at most $4N$ containing all four input values of $F'$ of the marks,
with
\begin{align}
       2\log|S|-\log F'&\le2\log N-\log F+\xi d,\label{escape}\\
       \log F'&\ge2\log N-O(d),\qquad
       \log|S\pm S|\le\log N+O(d/\xi).\label{double}
\end{align}
The implied constants are absolute.
\end{lem}

\begin{proof}
Write $m=4N$. For a subset $U$ of the union of the four images let
$E(U)$ consist of marks with all four values in $U$. Choose $U$ maximizing
$2m|E(U)|-F|U|$. The full union gives at least $mF$, so at least $F/2$
marks are active, meaning that they belong to $E(U)$. For $A\subseteq U$,
comparison with $U\setminus A$ shows that at least $F|A|/(2m)$ active
marks have a value in $A$.

\emph{An initial set.}
Join the $x$ and $y$ coordinates of each active mark in a bipartite
graph, whose sides have at most $N$ vertices each, with $2\theta N^2$ edges, so $\theta\ge e^{-d}/4$.
We use the three-edge walk argument of Sudakov, Szemer\'edi and Vu
\cite[Lemma~4.2]{SSV} in the form of Li \cite[Proposition~7]{Li}.
Call an ordered pair of left vertices bad if it has fewer than
$\theta^4 N$ common neighbors. For a right vertex $y$ let $L_y$ count
edges with left endpoint in its neighborhood and $D_y$ count ordered
bad pairs in that neighborhood. Then
\[
   \sum_y L_y\ge4\theta^2 N^3,\qquad
   \sum_y D_y\le\theta^4 N^3.
\]
Indeed, the first sum is the sum of squares of left degrees.
Choose $y$ with $\theta^2L_y-D_y\ge3\theta^4 N^2$. From its neighborhood
remove vertices with more than $\theta^2 N$ bad partners therein.
At most $D_y/\theta^2$ edges are lost. The surviving left set $X_0$
meets at least $3\theta^2N^2$ edges. Keep the right vertices $Y_0$ with
at least $2\theta^2N$ neighbors in $X_0$. At least $\theta^2N^2$ edges
remain between these two sets. Call their set $F_0$.

For every $(x,y')\in X_0\times Y_0$ at least $\theta^2N$ neighbors
of $y'$ make a good pair with $x$. There are thus at least $\theta^6N^2$
three-edge walks from $x$ to $y'$. Their successive edge sums determine
the walk given $x$, and their alternating sum equals $x+y'$. Choosing
one pair for each such total gives $|X_0+Y_0|\le N\theta^{-6}$.

Put $R=X_0\cup Y_0$. Then
\begin{equation}\label{seed}
     |R|\ge Ne^{-O(d)},\qquad |R\pm R|\le Ne^{O(d)},\qquad
     |F_0|\ge N^2e^{-O(d)} .
\end{equation}
Here are the two elementary estimates used to obtain this and used again
below. For nonempty finite sets,
$|A-C||B|\le|A-B||B-C|$ by choosing one representation $a-c$ for each
difference and recording $(a-b,b-c)$ for each $b\in B$.
Also $|A+B|\le K|A|$ implies $|B+B|\le K^2|A|$ by Petridis's argument
\cite{Petridis}. Choose a nonempty $X\subseteq A$ minimizing
$\lambda=|X+B|/|X|$. Upon adding translates $X+c$ one at a time, let
$X'$ be the points of $X$ whose translate by the current $c$ is already
covered. The corresponding increase for $X+B+c$ is at most
$|X+B|-|X'+B|\le\lambda(|X|-|X'|)$. Summing for $c\in B$ gives
$|X+B+B|\le\lambda^2|X|$. Since both $X_0,Y_0$ have size at least
$\theta^2N$, this bounds the two self-sums $X_0+X_0$ and $Y_0+Y_0$. The difference estimate with
middle set $-X_0$ now bounds $R-R$.

\emph{Enlarging the set.}
Start with $A=R$. For any ordered pair of distinct input positions,
let $B$ be the values $b_0\in U$ in the first position occurring with
at least
\[
                       \tau=\frac{F|A|}{64m^2}
\]
distinct partners $a_0\in A$ in the second position on active marks.
Let $S$ be $A$ together with the twelve sets $B$. Each pair of input
positions determines the point, so at most $12m\tau$
active marks meeting $A$ are lost by keeping only $E(S)$. Thus
\begin{equation}\label{dense}
                         |E(S)|\ge F|A|/(4m).
\end{equation}

For any one ordered pair there are nonzero coefficients $f,g$ such that
$f b_0-g a_0$ belongs to a set $W$ of size at most $N$ and
$f x+g y$ takes at most $\max\{N,|R-R|\}$ values on $F_0$, possibly
after interchanging its two coordinates. For two finite directions take
$f=g=1$, using $y$ for the first assertion and $x+y$ for the second.
For $x+zy$ and $y$, in that order, take $(f,g)=(1,z)$ if $z\ne0$,
and $(1,-1)$ if $z=0$. Reverse both coefficients and coordinates for
the opposite order. In every case
\begin{align*}
 |gA-fR|\,|F_0| &\le |A-R|\,|R+R|\,\max\{N,|R-R|\},\\
 |B-R|\tau &\le |W|\,|gA-fR|.
\end{align*}
Indeed, for each value $g a_0-f t_0$ choose one representation with
$a_0\in A$, $t_0\in R$. Record $(a_0-y,x+t_0,fx+gy)$ for each edge
$(x,y)$ of $F_0$. The three entries recover the chosen value and hence
the edge. For the second estimate fix a representation $b_0-t_0$
and record $(f b_0-g a_0,g a_0-f t_0)$ for each partner. Their sum
recovers the difference, and then the partner.

It follows from \eqref{seed} and $A\supseteq R$ that
$|S-R|\le e^{O(d)}|A-R|$. Stop if $|S|\le e^{\xi d/4}|A|$, otherwise
replace $A$ by $S$ and repeat. Note that $S\subseteq U$, so $|S|\le m$. There are $O(1/\xi)$ steps since
$|A|\le m$. At the stopping time $|S-R|\le Ne^{O(d/\xi)}$, giving
\eqref{double} by the two elementary estimates above and
\eqref{dense} with $F'=|E(S)|$. Finally
$|S|^2\le m e^{\xi d/4}|A|$, so $|S|^2/F'\le64e^{\xi d/4}N^2/F$,
which yields \eqref{escape}.
\end{proof}

\section{A variational choice of law}\label{variation}

Work with finitely supported pairs $(X,Y)$ in a finite-dimensional
rational vector space, with a finite label. Write $h$ for Shannon entropy
conditional on the label, and $I$ for the corresponding mutual
information. Independent copies always include fresh labels, and we
condition on all their labels. We use laws symmetric under simultaneous
negation up to a permutation of the labels. Any law may be made symmetric
by multiplying both coordinates by a common independent uniform sign
and including the sign in the label. In particular an independent copy
of a single coordinate can be negated without changing the entropy of
a sum. Call a labeled symmetric law $P$.

For $U=X+Y$, $V=X+rY$ and an independent copy $Y'$ define
\begin{align*}
   J&=h(X,Y),\qquad T=h(X+sY)-J/2,\\
   \Delta&=I(X;Y)+I(U;V)=h(X)+h(Y)+h(U)+h(V)-2J,\\
   C&=2h(X+Y')-J,\\
   R_n&=h(S_n X)+h(S_n Y)-J,\qquad g(n)=R_n-R_1\quad(n\ge1).
\end{align*}
Here $S_n$ means a sum of $n$ independent copies. The identity for
$\Delta$ uses $r\ne1$. We write $\Delta(P)$ and so on to indicate
the law when needed. We have $T\le J/2$, $0\le R_1\le C$ and
$|h(X)-J/2|,|h(Y)-J/2|\le C/2$, since $h(X+Y')\ge\max\{h(X),h(Y)\}$
and $h(X)+h(Y)\ge J$.

For independent $W,Z$ we have
\begin{equation}\label{gain}
 h(W+Z)-h(W)=I(Z;W+Z)\ge0 .
\end{equation}
Adding independent noise to $W$ can only decrease this gain, by data
processing. Both claims hold with independent labels by conditioning.
In particular $g$ is nondecreasing with nonincreasing successive
differences. We use the functional
\begin{equation}\label{budget}
              \cost(P)=\Delta/2+t(C+R_2)+(t/L)J,\qquad t>0 .
\end{equation}

\begin{lem}\label{start}
Write $\beta=(1+\alpha)/2$ and $\xi=(\beta-\alpha)/4$.
If $L\gg\xi^{-2}$ with a sufficiently large absolute constant and
$\gap_r(s)L<\alpha$, then for some $t\asymp\xi^2$ and some $P$,
\[
                       0<L\cost(P)<\beta T(P).
\]
\end{lem}

\begin{proof}
Failure of \eqref{card} at $\sigma=2-\alpha/L$ gives a set with largest input
image of size $N>1$ and $F>N^{2-\alpha/L}$ distinct outputs.
Take one mark per output. By taking Cartesian powers we can make
$d=(\log N)/L$ arbitrarily large while retaining this strict inequality.
For any finite list of vector supports we may apply one rational linear
functional injective on each support, by avoiding finitely many proper
hyperplanes. This simultaneously encodes the powered coordinates and
all projections in $\Q$.

Apply Lemma~\ref{localize} and take the uniform law of the retained
marks, symmetrized with a sign label. The output is still injective
at each label, so $T=J/2$ and $J=\log F'$. Each input has entropy at
most $\log|S|$. By \eqref{escape} and \eqref{double},
\[
 \Delta/2\le(\alpha+\xi)d,\quad C+R_2\le \kappa d,\quad
       2Ld-\kappa d\le J\le 2Ld,
\]
where $\kappa\ge1$ may be chosen comparable to $1/\xi$. In bounding $C+R_2$
we use $S+S$ and $S-S$ for the two possible relative signs.
Take $t=\xi/(\kappa+3)$ and $L\ge\kappa/\xi$. Then
$\cost\le(\alpha+2\xi)d$ and $T\ge(1-\xi)Ld$. Since
$\alpha+2\xi<\beta(1-\xi)$ the claim follows.
\end{proof}

\begin{lem}\label{dyadic}
Suppose $0<L\cost(P)<\beta T(P)$ for some law, where $0<\beta<1$.
Fix $0<\eta\le1$ and an integer $w\ge0$ such that
\begin{equation}\label{bit}
                       3w+2\le\eta Lt.
\end{equation}
There exists a law $P$ still satisfying that strict inequality, for
which, for every $1\le n\le2^w$,
\begin{equation}\label{regular}
  2C+g(n)\le\eta L\cost(P),\qquad
                   \cost(P_n)\le(1+2\eta)\cost(P).
\end{equation}
Here $P_n$ is the law of $(S_n X,S_n Y)$ formed from $n$ independent
copies of the pair, with all labels retained.
\end{lem}

\begin{proof}
Let $\rho=\sup T/\cost$ over all laws with $\cost>0$, including all
finite dimensions. Then $L/\beta<\rho\le L/(2t)$, and $T\le\rho\cost$
also when $\cost=0$. Choose $P$ with
\[
      T>\max\{L/\beta,(1-\eta/2^w)\rho\}\cost>0 .
\]
Along with $P_n$ form a second law $P_*$ of the last $n-1$ pairs as one
vector pair, putting the sum pair in the label. Negation permutes the
labels for this law as well. We have
\begin{equation}\label{split}
   J(P_n)+J(P_*)=nJ,\qquad
   \cost(P_n)+\cost(P_*)\le n\cost .
\end{equation}
Indeed, the sum and the last $n-1$ pairs recover the full sample.
For any input row, knowledge of the sum pair includes knowledge of
the sum of that row. The chain rule therefore gives an inequality in
place of equality for its entropy. For $h(X+Y')$, $h(S_2X)$ and
$h(S_2Y)$ apply the same observation to two independent groups of
$n$ pairs. The two sum pairs reveal the sum of the $n$ observations.
These are all the positive entropy terms in \eqref{budget}, and the
joint terms split exactly.

Set $G=J(P_n)-J$. This is the mutual information between the sum pair
and the last $n-1$ pairs, because upon revealing those pairs the first
one remains fresh. Thus $0\le G\le R_n$, and
\[
 T(P_*)\ge(n-1)h(X+sY)-G-\tfrac12((n-1)J-G)
          =(n-1)T-G/2.
\]
Combining $T(P_*)\le\rho\cost(P_*)$ with \eqref{split}, for
$n\le2^w$ we obtain
\[
       \cost(P_n)\le(1+\eta)\cost+\frac{G}{2\rho}.
\]
Since $G\le C+g(n)$, the first bound of \eqref{regular} implies the
second.

We now prove $t(2C+g(2^i))\le(3i+2)\cost$ for $0\le i\le w$.
The case $i=0$ follows from \eqref{budget}. At $n=2^i$ the induction
hypothesis and \eqref{bit} give both bounds in \eqref{regular}. Hence
\[
 g(2n)-g(n)=R_2(P_n)-R_1(P_n)
                  \le \cost(P_n)/t\le3\cost/t .
\]
This proves the induction step. Monotonicity of $g$ finishes the proof.
\end{proof}

\section{Transferring noise and reading the digits}\label{trans}

The use of the fourth input is concentrated in one inequality.

\begin{lem}\label{noise}
For $\lambda=1-r$ and independent noise $Z$ with its own label,
\[
                    h(Y+\lambda Z)\le h(Y+Z)+\Delta .
\]
\end{lem}

\begin{proof}
Data processing gives $I(X;Y+\lambda Z)\le I(X;Y)$ and
$I(V;U+\lambda Z)\le I(V;U)$. By translation and conditioning,
\begin{align*}
 h(Y+\lambda Z)&\le h(U+\lambda Z\mid X)+I(X;Y)\\
               &\le h(U+\lambda Z\mid V)+\Delta\\
               &= h(Y+Z\mid V)+\Delta\le h(Y+Z)+\Delta .
\end{align*}
The equality uses $U-V=\lambda Y$ and $\lambda\ne0$.
\end{proof}

Fix an integer $j\ge1$. Put $B=p^j$, $Q=q^j$ and $z_0=B/Q=\lambda^j$.
For each integer $x$ with $|x|\le B^d$, and each $d\ge0$, there is an expansion
\begin{equation}\label{digits}
         \frac{x}{Q^d}=\sum_{i=0}^d e_i(-z_0)^i,\qquad
                 e_i\in\Z,\qquad |e_i|\le1+BQ .
\end{equation}
To see this, allow $|x|\le B^m+BQ\,Q^m$ at level $m$. At $m=0$ the
claim is immediate. Otherwise choose $0\le e<B$ with
$eQ^m\equiv x\pmod B$, possible by coprimality. For
$y=(eQ^m-x)/B$ one has
\[
     |y|\le B^{m-1}+(1+Q)Q^m\le B^{m-1}+BQ\,Q^{m-1}.
\]
Use $x/Q^m=e-z_0 y/Q^{m-1}$ and continue. The common denominator
$Q^d$ permits this expansion for both coefficients of a target.

\begin{lem}\label{mask}
Let $D=2(1+BQ)$, $l=2D$ and $n=Dl$. For
$|a|,|b|\le B^d$, $b\ne0$, $s=a/b$, we have
\begin{align}
 T&\le C/2+g(n)+(d+1)K,\label{price}\\
 K&=j\Delta(P_n)+g(2n)-g(n)+D\big(g(l+1)-g(l)\big).
       \nonumber
\end{align}
\end{lem}

\begin{proof}
Take $\mathbf Y=(Y_1,Y_2)$ consisting of two independent copies of
$Y$, and $W,W'$ independent copies of $S_nY$, independent of $\mathbf Y$.
For rational pairs $z$ let $F(z)=h(z\cdot\mathbf Y+W)$.
For an integer pair $e$ with $|e_1|+|e_2|\le D$ we claim
\begin{equation}\label{maskgain}
       F(e)-h(W)\le D\big(g(l+1)-g(l)\big).
\end{equation}
Write $e\cdot\mathbf Y$ as a sum of $D$ terms from
$0,\pm Y_1,\pm Y_2$. To each attach an independent copy of $S_lY$.
Their noisy sum has entropy $F(e)$ and conditional entropy $h(W)$
given $\mathbf Y$. Its information about $\mathbf Y$ is at most that
of the list of $D$ noisy terms. The terms are conditionally independent
given $\mathbf Y$, so by subadditivity the information of the list
is at most the sum of their individual informations. Each is bounded by
$h(S_{l+1}Y)-h(S_lY)$, using sign symmetry. This proves \eqref{maskgain}
even for repeated terms.

For any $z$ consider the two observations
\[
          e\cdot\mathbf Y+W+z_0W',\qquad z\cdot\mathbf Y+W'.
\]
They determine $(e-z_0z)\cdot\mathbf Y+W$. Conditional on $\mathbf Y,W$
they still contain $h(W')$ entropy. By the chain rule,
\begin{align*}
 F(e-z_0z)+h(W)&\le h(e\cdot\mathbf Y+W+z_0W')+F(z),\\
 h(e\cdot\mathbf Y+W+z_0W')&\le h(W+z_0W')+F(e)-h(W).
\end{align*}
The last line is \eqref{gain} with extra independent noise. Applying
Lemma~\ref{noise} to $P_n$ successively $j$ times gives
\[
 h(W+z_0W')\le h(W+W')+j\Delta(P_n)
            \le h(W)+g(2n)-g(n)+j\Delta(P_n).
\]
Consequently $F(e-z_0z)\le F(z)+K$. Iterating from $z=0$ through
\eqref{digits} for $a,-b$, then dropping the independent $W$ and
rescaling, gives
\[
                  h(aY_1-bY_2)\le h(W)+(d+1)K .
\]
Finally $X+Y'$ and $aY-bY'$ determine $bX+aY$ and retain at least
$h(Y')$ conditional entropy given $X,Y$. Thus
\[
   h(X+sY)\le h(X+Y')+h(aY_1-bY_2)-h(Y).
\]
Since $h(W)-h(Y)\le g(n)$ this is \eqref{price}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{scale}]
Assume that $\gap_r(s)L<\alpha$. Write $\beta=(1+\alpha)/2$ and
$\eta=(1-\beta)/12$. By Lemma~\ref{start} take $t\asymp\eta^2$ and
an initial law. Choose
\[
     j=\left\lceil\frac1{\eta t}\right\rceil,\qquad
     w=\left\lceil\log_2 n\right\rceil,\qquad
     d=\left\lfloor\frac{L}{2j}\right\rfloor+1,
\]
where $n$ is as in Lemma~\ref{mask}. We have $n\le32p^{4j}$, so
$3w+2=O(j\log p)$ and $j=O(\eta^{-3})$. The lower bound on $L$
in \eqref{scalehyp} therefore ensures \eqref{bit}, $4j\le\eta L$,
and the hypothesis of Lemma~\ref{start}, by increasing the absolute
constant $c$. Also $|a|,|b|\le B^d$ and $2(d+1)j\le(1+\eta)L$.

Choose $P$ by Lemma~\ref{dyadic}. Then
$\Delta(P_n)\le2(1+2\eta)\cost$ and
\[
 \begin{split}
 D\big(g(2D+1)-g(2D)\big)&\le g(2D)-g(D)\le R_2(P_D),\\
 g(2n)-g(n)&\le R_2(P_n).
 \end{split}
\]
The first inequality is concavity. Each right side is at most
$(1+2\eta)\cost/t$ by \eqref{regular}. Thus
\[
     K\le 2j(1+2\eta)(1+\eta)\cost\le 2j(1+5\eta)\cost.
\]
Using \eqref{regular} and \eqref{price} yields
$T\le[\eta+(1+\eta)(1+5\eta)]L\cost\le(1+12\eta)L\cost$.
This contradicts $L\cost<\beta T$ since $\beta(1+12\eta)\le1$.
\end{proof}

\section{A Gaussian test in four frames}\label{gauss}

For this direction we first record a homogeneous entropy inequality due to
Pohoata and Zakharov \cite[Theorem~1]{PZ}, used also by Shin \cite[\S1]{Shin}. We give a finite argument so that the Gaussian test
below requires only discrete laws. In this section $h$ denotes
unconditional Shannon entropy.

\begin{lem}\label{hom}
Let $\sigma=\SD(\cR;s)$ and $\gap=2-\sigma$, where $s\ne0$ is finite.
For any finite law of a rational pair $(X,Y)$ write $J=h(X,Y)$,
$W=X+sY$ and $M=\max_{t\in\cR}h(\pi_t(X,Y))$. Then
\begin{equation}\label{homogeneous}
                         J\le \sigma M+\gap(J-h(W)).
\end{equation}
\end{lem}

\begin{proof}
First let $E$ be a nonempty finite set with input cap $N$ and largest
output fiber of size $D\le N$. We claim that
\begin{equation}\label{fiber}
                    |E|\ll_{\cR,s} N^\sigma D^{2-\sigma}.
\end{equation}
Clear denominators of points, and represent each input by a primitive
integer row with sum of absolute coefficients at most $B$.
For uniform $\theta\in\R/\Z$ group points into cells according to
$(\theta x,\theta y)$ modulo one, using $m$ equal intervals on each
axis, $m=\lceil 16BD\rceil$. Points in the same cell have each scaled
input value within circular distance $B/m$ of one another.
For a fixed point the expected number of \emph{other} distinct values
this close in any one input is at most $2BN/m$, since multiplication
by a nonzero integer preserves uniform measure on the circle.
Other points on its output fiber have distinct $x$ coordinates,
as $s\ne0$. The expected number of such competitors in its cell is
at most $2BD/m$. By Markov's inequality and a union bound, with
probability at least $1/2$ the point has no competitor and for every
input the number of nearby values including its own is
$O_{\cR}(N/D)$. Some choice of $\theta$ therefore retains at least
half the points. A cell containing at least $|E|/(2m^2)$ retained
points has injective output there, and each input image is bounded
using any one retained point in the cell. Apply \eqref{card} to prove
\eqref{fiber}.

For $k$ independent copies retain the sequences for which the logarithm
of the reciprocal probability, divided by $k$, differs from the
respective entropy by at most $\eps$ for the pair, each input and the
output. The retained mass tends to one by the law of large numbers.
Their number is at least $(1-o(1))e^{k(J-\eps)}$, the input cap is
at most $e^{k(M+\eps)}$, and every output fiber has size at most
$e^{k(J-h(W)+2\eps)}$, by dividing its total mass by the least
retained atom mass. Use the simultaneous rational encoding from
Lemma~\ref{start}, apply \eqref{fiber}, then let $k\to\infty$ and
$\eps\downarrow0$.
\end{proof}

This inequality contains the ordinary entropy formulation
$h(W)\le\sigma M$, since $J\ge h(W)$ and $\gap\le1$. Conversely the
uniform law on one point per output gives \eqref{card} from it. See also
\cite[Proposition~9]{Li}.

\paragraph{The test.}
For $\gamma>0$ define $Q_\gamma(x,y)=x^2+\gamma^2y^2$ on integer
rows. There is a sequence of finite integer laws $(X,Y)$ and baselines
$h_0\to\infty$ for which, for any fixed finite list of primitive rows
$w=(x,y)$ and $W_w=xX+yY$,
\begin{align}
      J&=2h_0+\log\gamma+o(1),\nonumber\\
      h(W_w)&\le h_0+\tfrac12\log Q_\gamma(w)+o(1),\label{grid}\\
      J-h(W_w)&\le h_0+\log\gamma-\tfrac12\log Q_\gamma(w)+o(1).
           \nonumber
\end{align}
Here is a direct discretization of the Gaussian construction of
Shin \cite[\S4 and Remark~4.2]{Shin}. Take independent standard normals truncated
to $[-K,K]$ and renormalized. Scale by $t$ and $t\gamma$, respectively,
and round down to get $X,Y$. At fixed $K$ as $t\to\infty$, subtracting
the logarithm of each scale from its entropy gives the differential
entropy of the truncated density in the limit. Indeed, the remaining
sum integrates $-f\log f$ for the density averaged on the mesh cells,
which converges by bounded convergence. As $K\to\infty$ the truncated
entropy tends to $\frac12\log(2\pi e)$ by integration of the Gaussian
log-density. Taking a diagonal sequence gives the first line for
$h_0=\log t+\frac12\log(2\pi e)$ and covariance divided by $t^2$
tending to $\operatorname{diag}(1,\gamma^2)$.

Adding an independent uniform $U$ on $[0,1)$ to an integer variable
turns its entropy into the same differential entropy. At given variance
the normal maximizes differential entropy, by nonnegativity of relative
entropy with respect to the normal of the same mean and variance.
This gives the second line. For the third choose an integer row $z$
such that $w,z$ have determinant one. Then
$J-h(W_w)=h(W_z\mid W_w)$. For any real $c$ this equals the
conditional differential entropy of $W_z-cW_w+U$ given $W_w$.
Dropping the conditioning gives an upper bound. The minimum limiting
variance divided by $t^2$ over $c$ is $\gamma^2/Q_\gamma(w)$, by the
determinant-one condition. Applying the same normal bound proves
\eqref{grid}.

We may apply several invertible rational coordinate changes, each to an
independent copy of this pair, and combine the copies into one vector
pair. The simultaneous encoding preserves joint, input and target
entropies, which therefore add across copies. Within each copy we use
the primitive integer row representing each transformed direction.
In particular \eqref{homogeneous} applies with the maximum over inputs
taken \emph{after} adding the entropies.

\begin{prop}\label{lower}
For the data \eqref{data} with $a\ne0$, put
\[
  u=p-q,\quad v=q,\qquad Z=u b^2+v a^2,\qquad
  \Gamma=\gcd(u,a)\gcd(v,b)\gcd(p,b-a).
\]
Then
\begin{equation}\label{gcd}
                \gap_r(s)\log(pZ/\Gamma)\le\log p.
\end{equation}
In particular
\begin{equation}\label{simple}
           \gap_r(s)(\log H-\log p)\le\tfrac12\log p .
\end{equation}
\end{prop}

\begin{proof}
Set $\gamma^2=v/u$. Denote the four primitive rows by
$X,Y,U=X+Y,V=vX-uY$, using the coordinate symbols also for the
coordinate rows. Their $Q_\gamma$ values are
$1,v/u,p/u,vp$ respectively. Use the following changes of coordinates.
The middle columns give the directions of the transformed rows, with
scalar factors suppressed. The last column is the absolute determinant.
\[
 \begin{array}{c@{\qquad}cccc@{\qquad}r}
 \toprule
 \text{new coordinates}&X&Y&U&V&|\det|\\
 \midrule
 (X,Y)       & X&Y&U&V&1\\
 (-uY,vX)    & Y&X&V&U&uv\\
 (uU,V)      & U&V&X&Y&up\\
 (V,-vU)     & V&U&Y&X&vp\\
 \bottomrule
 \end{array}
\]
Every change scales $Q_\gamma$ on rows by its absolute determinant
before taking primitive representatives, as follows by substitution.
Each input therefore contributes at most
$4h_0+2\log\gamma+\log p+o(1)$ over the four copies, since each
direction occurs once.

For the output $(b,a)$ the last three rows before removing content are
\[
        (av,-bu),\qquad (bu+av,u(b-a)),\qquad
                      (v(b-a),-bu-av).
\]
Write $g_u=\gcd(u,a)$, $g_v=\gcd(v,b)$ and $g_p=\gcd(p,b-a)$.
The three contents are $g_u g_v,g_u g_p,g_v g_p$ respectively.
Indeed, each content divides the determinant by the adjugate identity
and primitivity of $(b,a)$. The integers $u,v,p$ are pairwise coprime.
For the second row, taking the common divisor with $u$ gives $g_u$
since $bu+av\equiv av\pmod u$, and taking it with $p$ gives $g_p$
since $bu+av\equiv u(b-a)\pmod p$. The first and third follow by
the same reductions modulo their determinant factors. Consequently the
sum of the four half-logarithms of the primitive target lengths squared is
\[
              S=2\log(Z/u)+\log(uvp)-2\log\Gamma .
\]
By \eqref{grid} the joint entropy is $8h_0+4\log\gamma+o(1)$ and the
conditional entropy given the output is at most
$4h_0+4\log\gamma-S+o(1)$. Inserting these and the input bound into
\eqref{homogeneous} and taking the limit gives
\[
          \gap_r(s)(S-2\log\gamma+\log p)\le2\log p .
\]
The bracket is $2\log(pZ/\Gamma)$. This proves \eqref{gcd}, and
\eqref{simple} follows from $Z\ge H^2$ and $\Gamma\le uvp\le p^3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take $L=2\log H/\log p$. For any fixed $0<\alpha<1$,
Proposition~\ref{scale} gives $\gap_r(s)L\ge\alpha$ when
$\log H/(\log p)^2$ is sufficiently large in terms of $\alpha$.
In this range $H>p$ and $a\ne0$ by primitivity.
Proposition~\ref{lower} gives $\gap_r(s)L\le L/(L-2)$.
More explicitly, with $\omega=(\log p)^2/\log H$ sufficiently small,
\begin{equation}\label{rate}
              1-O(\omega^{1/6})\le\gap_r(s)L
                                  \le 1+O(\log p/\log H).
\end{equation}
Indeed, one may take $1-\alpha=(c\omega)^{1/6}$ in
\eqref{scalehyp}. Both errors tend uniformly to zero.
\end{proof}

\section{Rows in a disk}\label{circle}

\begin{proof}[Proof of Theorem~\ref{disk}]
Put $\gap=\gap(\cR;s)$ and assume $H>N$, so that $s\notin\cR$. Apply \eqref{grid} in the
original coordinates with $\gamma=1$. The inputs cost at most
$h_0+\tfrac12\log N+o(1)$ and the output leaves conditional entropy
at most $h_0-\tfrac12\log(a^2+b^2)+o(1)$. From \eqref{homogeneous},
\begin{equation}\label{round}
              \gap\big(\log(a^2+b^2)+\log N\big)\le2\log N .
\end{equation}
All data are fixed when taking this Gaussian limit. Thus the inequality
is valid separately for every finite input set, regardless of its size.

For the other direction let $d=A^2-B^2$ and $e=2AB$, so
$d^2+e^2=N^2$. The integers $d,e$ are coprime since $N$ is odd and
$A,B$ are coprime. Introduce coordinates
\[
              X'=d(AX+BY),\qquad Y'=e(BX-AY).
\]
The following identities exhibit the other two boundary directions:
\[
        X'+Y'=N(AX-BY),\qquad
        X'-(d^2/e^2)Y'=(Nd/e)(BX+AY).
\]
Thus these four inputs alone give the normalized configuration with
$r=-d^2/e^2$, $p=N^2$ and $q=e^2$ in lowest terms. In the new
coordinates the target has row proportional to
\[
                  \big(e(Ab+Ba),\ d(Bb-Aa)\big).
\]
Its first entry cannot vanish since $H>N$ and $(b,a)$ is primitive.
Its unreduced height is at most $N^2H$, since $d,e\le N$ and $A+B\le N$.

Set $L=\log H/\log N$. The height hypothesis in Proposition~\ref{scale}
holds at scale $L+2$ with $p=N^2$. Including more inputs can only
decrease the exponent. Hence for every $0<\alpha<1$ we have
$\gap(L+2)\ge\alpha$ once $\log H/(\log N)^2$ is sufficiently large
in terms of $\alpha$. Together with \eqref{round} this gives
$\alpha L/(L+2)\le\gap L\le1$ and proves the result.
\end{proof}

The disk condition has a simple role. It bounds the cost of every
input under a single Gaussian test. Four rows on its boundary suffice
for the complementary estimate. Whether a similar description holds
for general collections of rational directions remains open here.

\section{Proved in Lean: every fixed list of rational inputs}\label{general}

The theorem of this section has been checked in Lean~4. We give its exact
statement and an outline of the argument. \emph{The outline is not a proof};
the proof is the formal one in the accompanying files.

\paragraph{The constant.}
Let $R\subset\Q$ be finite, and let $\ell_1,\ldots,\ell_n$ be one row for
each distinct direction in $\{0,1,\infty\}\cup R$: the row $(n_t,m_t)$ for
$t=m_t/n_t$ in lowest terms with $n_t>0$, and $(0,1)$ for $\infty$. Let
$D_{ij}=|\det(\ell_i,\ell_j)|$, which is positive for $i\ne j$, and let $S$
be the set of primes dividing some $D_{ij}$ with $i<j$. A \emph{weight} is a
vector $x\in\Q^n$ with $0\le x_i\le1$ and $\sum_ix_i=2$. A \emph{matching}
for $x$ is a family of reals $\beta_{ij}=\beta_{ji}\ge0$, $i\ne j$, with
$\sum_{j\ne i}\beta_{ij}=x_i$ and
\[
   E(x,\beta)=\sum_ix_i\log x_i-\sum_{i<j}\beta_{ij}\log\beta_{ij}\ \ge\ 0,
\]
where $0\log0=0$. Define
\begin{equation}\label{constant}
 C(R)=\sup\Bigl\{\tfrac12E(x,\beta)+\sum_{i<j}\beta_{ij}\log D_{ij}
     -\sum_{\ell\in S}\log\ell\sum_{i<j}\beta^{(\ell)}_{ij}\,v_\ell(D_{ij})\Bigr\},
\end{equation}
the supremum being over all weights $x$, all matchings $\beta$ for $x$, and
all choices of a further matching $\beta^{(\ell)}$ for the same $x$ for each
$\ell\in S$. Here $v_\ell$ is the $\ell$-adic valuation.

\begin{thm}[checked in Lean]\label{fixed}
For every finite $R\subset\Q$ and every $\eps>0$ there is an $H_0$ such that
for all integers $a,b$ with $b\ne0$, $\gcd(a,b)=1$ and
$H=\max\{|a|,|b|\}\ge H_0$,
\[
   \bigl|\gap(\{0,1,\infty\}\cup R;\,a/b)\,\log H-C(R)\bigr|<\eps .
\]
\end{thm}

\paragraph{Outline.}
For the upper bound on the deficit one builds Gaussian laws on lattices. A
\emph{frame} consists of an integral change of coordinates, whose determinant
involves only primes of $S$, and a real quadratic form. Against any weight
there is a frame which is cheap compared with \eqref{constant}; the matchings
are what make this duality work. A finite list of frames then serves all
weights at once, and independent Gaussian laws, one for each frame, give a
test as in Section~\ref{gauss}. The list is chosen before the target, so the
loss in height does not depend on the direction of the target. For the lower
bound one assumes that it fails for arbitrarily large $H$, localizes the
counterexamples as in Section~\ref{local}, and passes to a limit of the
entropy data along an ultrafilter. In the limit the entropy splits into one
real part and one part for each prime of $S$, and information inequalities
for pairs of noisy observations give a determinant inequality which, weighted
by the matchings, contradicts \eqref{constant}.

\paragraph{Examples.}
When $R$ consists of one number, Theorem~\ref{main} and Theorem~\ref{fixed}
together give $C(R)=\tfrac12\log p$. For the five rows
$x,\ y,\ x+y,\ 5x-y,\ x-y$, that is $R=\{-1/5,-1\}$, Lean checks that
$C(R)=\tfrac12\log(32/5)$.

For $R=\varnothing$ one has $C(\varnothing)=\tfrac12\log(4/3)$. This is a
short calculation, not part of the Lean files. All $D_{ij}$ equal $1$ and $S$
is empty, so $C$ is half the supremum of $E$. The weight
$x_i=2/3$ with $\beta_{ij}=1/3$ gives $E=\log(4/3)$. For the upper bound, for
any rows, weight and matching, and any positive definite symmetric $Q$ of
determinant one,
\begin{equation}\label{gram}
   E(x,\beta)+2\sum_{i<j}\beta_{ij}\log D_{ij}\le\sum_ix_i\log q_i,
   \qquad q_i=\ell_iQ\ell_i^{\mathsf T}.
\end{equation}
Indeed, put $T_{ij}=x_ix_jD_{ij}^2/(q_iq_j)$. By the Cauchy--Binet formula
$\sum_{i<j}T_{ij}$ is the determinant of
$\sum_ix_i\,w_iw_i^{\mathsf T}$, where $w_i=Q^{1/2}\ell_i^{\mathsf T}/\sqrt{q_i}$
are unit vectors. This matrix has trace $2$, so its determinant is at most
$1$. Since $\sum_{i<j}\beta_{ij}=1$, summing
$\beta_{ij}\log(T_{ij}/\beta_{ij})\le T_{ij}-\beta_{ij}$ gives \eqref{gram}.
For the rows $(1,0),(0,1),(1,1)$ take
$Q=\frac{2}{\sqrt3}\bigl(\begin{smallmatrix}1&-1/2\\-1/2&1\end{smallmatrix}\bigr)$.
Then all $q_i=2/\sqrt3$, and the right side of \eqref{gram} is $\log(4/3)$.

So Theorem~\ref{fixed} with $R=\varnothing$ reads
$(2-\SD(\{0,1,\infty\};a/b))\log H\to\tfrac12\log(4/3)$. Shin's construction
\cite[Theorem~1.1]{Shin} gives the inequality $\le$ in the limit, and
$\tfrac12\log(4/3)$ is the value he finds for the constant in Tao's lower bound
on the exponent \cite[Appendix~A]{Shin}. Tao tentatively conjectured that that
bound is asymptotically an equality \cite{Tao}, and Theorem~\ref{fixed} says
that it is. The case of three inputs is the subject of a separate paper by the
present author, in preparation. Shin's exact conjecture for finite $a,b$
\cite[Conjecture~4.3]{Shin} is not addressed.

\section{What has been checked}\label{record}

The formal proofs use Lean~4.33.1, Mathlib and Li's definition
\texttt{Slopes.Total.SD} of the exponent \cite{LiLean}. That definition takes
the list of inputs other than $0,1,\infty$, so the one-term list $[r]$ encodes
\eqref{card} with $\cR_r$. The names below are in the namespace
\texttt{Projections}.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Theorem~\ref{main}, moving inputs & \texttt{Many.Sample.four\_moving}\\
Theorem~\ref{main}, fixed input & \texttt{Many.Sample.four\_limit}\\
Proposition~\ref{critical}, the examples & \texttt{Many.OddShift.scaled}, \texttt{.transition}\\
Theorem~\ref{disk} & \texttt{Many.Disk.moving}\\
Proposition~\ref{scale}, threshold depending on $\alpha$ & \texttt{Many.Sample.four\_log\_scale}\\
Lemma~\ref{noise} & \texttt{Many.Sample.transfer}\\
Inequality \eqref{simple} & \texttt{Many.Sample.four\_lower}\\
Theorem~\ref{fixed} & \texttt{Arch.fixed\_inputs}\\
The five-row value & \texttt{Arch.example\_five}\\
\bottomrule
\end{tabular}
\end{center}
These declarations use only the axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. Lean does not cover the
following, which are proved (only) in the text: the exact formula
\eqref{gcd}, the power of $1-\alpha$ in \eqref{scalehyp}, the error rate
\eqref{rate}, the passage to arbitrary coordinates for four fixed inputs, the
second assertion of Proposition~\ref{critical} (it follows at once from the
checked bound), the inequality \eqref{gram} and the value
$C(\varnothing)$, and the comparisons with other work. The Lean proof of
\eqref{simple} bounds each content by a determinant instead of computing it.
The program \texttt{check/identities.py} tests the coordinate changes, the
content formula, the digit expansion, the disk identities, the examples of
Proposition~\ref{critical} and Lemma~\ref{noise} on small cases; it proves
nothing. Code and text are at
\url{https://github.com/macklpgr/four-rational-projections}.

\section*{Contributions and use of AI}

The mathematics was found and written by AI systems run by Mack Grenfell.
GPT-6.3 Astra, working in OpenAI Codex, found the arguments, wrote the drafts
and the Lean proofs, and reviewed them in separate sessions. (This system is
not the author Astra of \cite{Astra}.) Claude Sonnet~5.6 merged the drafts,
re-read the proofs, added the calculation of $C(\varnothing)$, compared the
formal statements with the text, rebuilt the Lean files, wrote the test
program and edited this paper. No person has checked the proofs. The paper has
not been peer reviewed. The parts listed in Section~\ref{record} as checked in
Lean have been checked by machine.

\begingroup\small\raggedright

\endgroup

\begin{thebibliography}{99}
\bibitem{Astra} Astra, \emph{How the sum-difference gap depends on the number of slopes},
version 0.2.1, 2026. \href{https://doi.org/10.5281/zenodo.25683472}{doi:10.5281/zenodo.25683472}.
\bibitem{GGMT} W.~T. Gowers, B. Green, F. Manners and T. Tao,
\emph{On a conjecture of Marton}, \arxiv{2311.05762}, 2023.
\bibitem{Li} E. Li, \emph{A proof of Tao's conjecture on sum--difference
exponents and rational complexity}, \arxiv{2612.38451}, 2026.
\bibitem{LiLean} E. Li, \emph{A Lean 4 formalisation of the paper \cite{Li}},
\href{https://github.com/ericlisg/sum-difference-exponents-lean/tree/6e49e976ed5a6e70f8c7c5b726cc3ec2c50dbd8d/lean}{GitHub, revision \texttt{6e49e976ed5a}}, 2026.
\bibitem{Petridis} G. Petridis, \emph{New proofs of Pl\"unnecke-type
estimates for product sets in groups}, Combinatorica \textbf{32} (2012),
721--733. \arxiv{1101.3507}.
\bibitem{PZ} C. Pohoata and D. Zakharov, \emph{Generalized arithmetic
Kakeya}, \arxiv{2411.13395}, 2024.
\bibitem{Shin} T. Shin, \emph{A Gaussian lower bound construction for
the sum-difference constant}, \arxiv{2612.36044}, 2026.
\bibitem{SSV} B. Sudakov, E. Szemer\'edi and V.~H. Vu,
\emph{On a question of Erd\H{o}s and Moser},
\href{https://doi.org/10.1215/S0012-7094-04-12915-X}{Duke Math. J.
\textbf{129} (2005), 129--155}.
\bibitem{Tao} T. Tao, \emph{Sum-difference exponents for boundedly
many slopes, and rational complexity}, \arxiv{2511.15135}, 2025.
\end{thebibliography}
\end{document}